\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,booktabs,enumitem,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{remark}

\numberwithin{equation}{section}
\hypersetup{pdftitle={A one-ninth color class in a five-coloring of a planar graph},pdfauthor={Leilei Zhang},pdfsubject={Hand-checkable planar coloring bounds}}
\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\title{A one-ninth color class in a five-coloring of a planar graph}
\author{Qi Ma}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Inoue, Kawarabayashi and Miyashita proved, without computer assistance,
that every planar graph has a proper five-coloring with one color class of
size at most one sixth of its order. We obtain one ninth by a proof using
local reductions, discharging and a potential on the $5$-core. More
precisely, if $K$ is the $5$-core of a simple planar graph $G$, then $G$
has a proper five-coloring whose fifth class has size at most
$\lfloor(|E(K)|-2|V(K)|)/9\rfloor$. In particular, this size is at most
$\lfloor(|V(G)|-6)/9\rfloor$ when $|V(G)|\ge6$.
The proof does not use the Four Color Theorem or computer enumeration.
We also record an elementary consequence of Petersen's theorem that
answers the corresponding question for cubic edge-coloring, and explain
its relation to stronger known bounds.
\end{abstract}

\section{Introduction}

All graphs in this paper are finite and simple, unless stated otherwise.
A proper vertex-coloring assigns different colors to adjacent vertices;
a proper edge-coloring assigns different colors to edges with a common
end. A color may be unused. The Five Color Theorem of Heawood
\cite{Heawood} implies that every planar graph $G$ has a five-coloring
with a color class of size at most $|V(G)|/5$. The Four Color Theorem
\cite{AppelHaken,AppelHakenKoch,RSST} makes this class empty.
The question considered here concerns a proof that can be checked by
hand and does not use the Four Color Theorem.

There are several established approaches to this question about proof
methods. For independent sets, Albertson \cite{Albertson} proved the
bound $2|V(G)|/9$ without the Four Color Theorem, and Cranston and
Rabern \cite{CranstonRabern} improved it to $3|V(G)|/13$.
These results concern the size of a large independent set; they do not
require the remaining graph to be four-colorable. For five-coloring
itself, Chiba, Nishizeki and Saito \cite{Chiba} obtained a linear-time
algorithm, while Thomassen \cite{Thomassen} proved the stronger
five-list-coloring theorem: a proper coloring exists from any assigned
lists of at least five colors per vertex. Neither statement prescribes
a small color class.

Inoue, Kawarabayashi and Miyashita \cite{IKM} considered this last
requirement directly. They proved that every planar graph $G$ has a
five-coloring with a color class of size at most $|V(G)|/6$, by a
hand-checkable proof that also yields an $O(|V(G)|^2)$-time algorithm.
They asked whether the coefficient could be reduced to $1/7$ or below
within this approach. Their proof uses local configurations for which
at most one new vertex needs the fifth color. We retain those local
certificates, supplement the local configurations and their degree-nine
analysis, and charge each extension to a potential rather than to the
number of deleted vertices.

For a graph $G$, let $K(G)$ be its $5$-core: the induced graph left after
repeatedly deleting vertices of current degree at most four. This graph
is independent of the deletion order. Define
$P(G)=|E(K(G))|-2|V(K(G))|$, with $P(G)=0$ if $K(G)$ is empty.
Our main result is the following.

\begin{theorem}\label{thm:main}
Every simple planar graph $G$ has a proper coloring with colors
$1,2,3,4,5$ such that its fifth color class $C_5$ satisfies
\[
 |C_5|\le \left\lfloor\frac{P(G)}9\right\rfloor.
\]
Consequently, $|C_5|\le |V(G)|/9$ for every $G$, and
$|C_5|\le\lfloor(|V(G)|-6)/9\rfloor$ when $|V(G)|\ge6$.
\end{theorem}

The contribution of Theorem~\ref{thm:main} is the proof without the
Four Color Theorem, not an improvement on the unrestricted existence
statement implied by that theorem. No claim of optimality is made for
the coefficient $1/9$. The potential distinguishes the local
configurations that cost one fifth-colored vertex from the few cases
in which the potential decreases by less than nine. The latter cases
have at most two fewer edges than a triangulation and at most two
vertices whose degree exceeds five.
We handle them by local deletion, permutations of the ordinary colors
in components of the complement, and a Kempe-chain argument for a wheel
with five rim vertices. The finite classification for that wheel is
proved explicitly in the appendix. The only finite-order
four-colorability theorem used is Franklin's classical theorem
\cite{Franklin} for graphs on at most $25$ vertices; in fact, our use
is restricted to graphs on at most $18$ vertices.

Inoue, Kawarabayashi and Miyashita \cite[Section~6]{IKM} also asked for
a proper four-edge-coloring of every $2$-connected cubic planar graph
with a color class of size at most $k'|E(G)|$, where $k'<1/4$.
Vizing's theorem \cite{Vizing} gives $1/4$, whereas the Four Color
Theorem, through Tait's equivalence, gives zero; see \cite{Thomas}.
Petersen's perfect matching theorem \cite{Petersen} already gives
$k'=2/9$, even without planarity. We include the short proof in
Section~\ref{sec:edges} to distinguish this classical consequence from
Theorem~\ref{thm:main}.

Stronger bounds for this edge question follow from earlier work on
cubic graphs. Albertson and Haas \cite{AlbertsonHaas} proved that a
simple cubic graph has a three-edge-colorable subgraph containing at
least $13|E(G)|/15$ edges. The theorem of Mkrtchyan and Steffen
\cite{MkrtchyanSteffen}, which allows a maximum such subgraph to have
a matching as its complement, then gives a four-edge-coloring with
$|E_4|\le2|E(G)|/15$. Candr\'akov\'a and Luko\v tka
\cite{CandrLuk} proved that every connected bridgeless cubic graph
other than the Petersen graph has a $2$-factor with at most
$6|V(G)|/35$ odd cycles. The same cycle-coloring construction gives
$|E_4|\le4|E(G)|/35$ for every $2$-connected cubic planar graph.
We give this deduction after the elementary $2/9$ bound. Steffen
\cite[Theorem~3.3]{Steffen} obtained $|E_4|\le |E(G)|/12$ for
connected bridgeless cubic graphs of order at least $16$. The proof
of that result uses the computer-assisted small-graph classification
of Brinkmann and Steffen \cite{BrinkmannSteffen}; it is included here
as background and is not an input to our proofs. Thus the
edge question admits answers from established results, independently
of the new vertex-coloring argument.

Section~\ref{sec:prelim} contains the extension and potential lemmas.
Section~\ref{sec:blocks} proves the required unavoidable-configuration
statement. Section~\ref{sec:vertexproof} proves
Theorem~\ref{thm:main}, and Section~\ref{sec:edges} treats the edge
question. Appendix~\ref{app:wheel} contains the five-wheel extension
used in the proof. References to lemma and figure numbers in \cite{IKM} refer
to its arXiv version, arXiv:2510.15407v1.

\section{Extension lemmas}\label{sec:prelim}

Throughout the proof, graphs are simple and have a fixed plane embedding.
We use $d_G(v)$ and $N_G(v)$ for the degree and neighborhood of $v$,
$\delta(G)$ for the minimum degree, and $G[X]$ for the subgraph induced
by $X$. The notation $G-X$ means deletion of the vertices in $X$.
For disjoint vertex sets $A,B$, $E(A,B)$ is the set of edges between them. A
triangulation has at least three vertices and every face is bounded by a
triangle. Colors $1,2,3,4$ are called ordinary colors. When extending a
coloring of $G-X$, we may change ordinary colors outside $X$, but the set
of vertices already colored $5$ remains unchanged. Thus an extension
without a new fifth-colored vertex colors every vertex of $X$ with an
ordinary color.

For distinct ordinary colors $i,j$, an $ij$-component is a connected
component of the subgraph induced by the vertices of colors $i,j$.
A Kempe interchange exchanges $i$ and $j$ on one such component;
it preserves properness and fixes every vertex of color $5$.

\begin{lemma}\label{lem:lowdegree}
Let $v$ be a vertex of degree at most four in a plane graph $G$. Every
proper five-coloring of $G-v$ extends to $G$ without a new fifth-colored
vertex. The same statement holds for a sequence of vertices, each of
degree at most four when it is deleted.
\end{lemma}

\begin{proof}
Delete the existing fifth color class and apply the standard degree-four
Kempe extension; see \cite[Section~3]{IKM}. This uses only ordinary
colors. Reinsert the fifth color class, whose vertices and colors have
not changed. For a deletion sequence, apply this argument in reverse
order.
\end{proof}

We use Franklin's theorem that every planar graph on at most $25$
vertices is four-colorable \cite{Franklin}. Only its consequence for
graphs on at most $18$ vertices is needed below. This is an independent
finite-order result and does not use the Four Color Theorem.

\begin{lemma}\label{lem:potential}
The function $P$ is nonnegative and is monotone under taking subgraphs.
If $d_G(v)\leq4$, then $P(G-v)=P(G)$. It is additive over the components
of $G$.
\end{lemma}

\begin{proof}
The degree sum in a nonempty $5$-core $K$ is at least $5|V(K)|$.
Consequently, $P(G)\geq |V(K)|/2\geq0$.

Let $G'$ be a subgraph of $G$, and write $K=K(G)$ and $K'=K(G')$.
Every subgraph of minimum degree at least five is contained in the
$5$-core, so $K'\subseteq K$. Let $A=V(K)\setminus V(K')$, let $a=|A|$,
and let $e$ and $b$ be the numbers of edges of $K$ within $A$ and from
$A$ to $V(K')$, respectively. Let $s$ count the edges of $K$ with both
ends in $V(K')$ that are absent from $K'$. Since $2e+b\geq5a$,
\[
 P(G)-P(G')=e+b+s-2a\geq\frac{a+b}{2}+s\geq0.
\]
A vertex of degree at most four belongs to no subgraph of minimum degree
at least five. Its deletion therefore leaves the $5$-core unchanged.
Finally, taking a $5$-core commutes with taking components, which proves
additivity.
\end{proof}

We next record the color-permutation argument used in the proof. Suppose
that a vertex set $X$ has been colored with ordinary colors and that a
component $R$ of $G-X$ has already been five-colored. A pair $(i,j)$ of
ordinary colors is \emph{forbidden} if an edge from $R$ to $X$ joins a
vertex currently colored $i$ to a vertex colored $j$. A permutation
$\pi$ of the ordinary colors is compatible with these edges precisely
when $(i,\pi(i))$ is not forbidden for every $i$. Applying $\pi$ in $R$
and fixing color $5$ preserves properness inside $R$.

\begin{lemma}\label{lem:permutation}
If there are at most five forbidden pairs and no row or column of the
$4\times4$ forbidden-pair matrix contains four pairs, then a compatible
permutation exists.
\end{lemma}

\begin{proof}
Apply Hall's theorem \cite{Hall} to the bipartite graph of allowed pairs. If $r$
rows violate Hall's condition, their allowed columns number at most
$r-1$. Those rows contain at least $r(5-r)$ forbidden pairs. For $r=1$
this requires a full row; for $r=2$ or $3$ it requires at least six
forbidden pairs; and for $r=4$ it requires a full column. All four
possibilities are excluded.
\end{proof}

\begin{lemma}\label{lem:triangle}
Let $X\subseteq V(G)$ induce a triangulation on $h$ vertices, where
$5\leq h\leq13$. Suppose that all vertices of $X$ have degree at most
five in $G$, except possibly one vertex of degree at most six. Every
proper five-coloring of $G-X$ extends to $G$ without a new fifth-colored
vertex.
\end{lemma}

\begin{proof}
Franklin's theorem supplies a four-coloring of $G[X]$. Each component
$R$ of $G-X$ lies in one face of $G[X]$, with boundary triangle $F$.
Write $B=G[X]$. If $h\geq6$, the planar edge bound on $B-V(F)$ yields
\[
 \sum_{v\in V(F)}d_B(v)
 =|E(B)|-|E(B-V(F))|+3
 \geq(3h-6)-(3h-15)+3=12.
\]
If $h=5$, the two vertices outside $F$ span at most one edge, and the
same sum is at least $9-1+3=11$. Since the degrees in $G$ on $F$ sum
to at most $16$, at most five edges join $F$ to $G-X$. Also
$d_B(v)\geq3$, so each vertex of $F$ has at most three neighbors outside
$X$.

The three vertices of $F$ have distinct colors. Thus the matrix for $R$
has at most five forbidden pairs, each row has at most three pairs,
and each column has at most three pairs. Lemma~\ref{lem:permutation}
provides a compatible permutation. Perform it independently in every
component of $G-X$. There are no edges between different components,
and every permutation fixes color $5$.
\end{proof}

The next two lemmas treat small subgraphs whose vertices all have degree
five in the original graph. We repeatedly use the following consequence
of the Jordan curve theorem. Two disjoint connected subgraphs in a disk
cannot have attachment points on its boundary in alternating order.
Attachment edges incident with the same boundary vertex may be separated
on a sufficiently close boundary curve, in their cyclic order. Thus the
statement also applies to attachment incidences, even when some of their
interior ends coincide.

\begin{lemma}\label{lem:k4zero}
Let $G[A]\cong K_4$, and suppose that $d_G(v)=5$ for every $v\in A$.
Every proper five-coloring of $G-A$ extends to $G$ without a new
fifth-colored vertex.
\end{lemma}

\begin{proof}
Assign four distinct ordinary colors to $A$. Each vertex of $A$ has two
neighbors outside $A$. A component $R$ of $G-A$ lies in a triangular
face of $G[A]$. Its forbidden-pair matrix has at most six entries, at
most three in a row and at most two in a column. If Hall's condition
fails, the formula $r(5-r)$ in the proof of
Lemma~\ref{lem:permutation} shows that exactly two rows are forbidden in
all three used columns. Consequently, $R$ contains all six attachment
edges at that face, and each boundary vertex has one neighbor of color
$\alpha$ and one of color $\beta$ in $R$, for two distinct ordinary
colors $\alpha,\beta$.

Let $\gamma,\delta$ be the other ordinary colors. Consider the three
$\alpha$-colored attachment incidences. If an
$\alpha\gamma$-component of $R$ contains some but not all of them,
interchange $\alpha$ and $\gamma$ on that component. The forbidden
colors in the three used columns are now $\{\alpha,\beta\}$ or
$\{\gamma,\beta\}$, and both pairs occur. Thus no two rows are
forbidden in all three columns. The row and column bounds still hold,
so Hall's condition now holds. The same argument applies to a
$\beta\delta$-component containing some but not all of the
$\beta$-colored attachment incidences.

Suppose neither interchange is possible. Then one
$\alpha\gamma$-component contains all three $\alpha$-incidences, and
one $\beta\delta$-component contains all three $\beta$-incidences.
These components are disjoint. On the boundary of the face, there are
three successive pairs of incidences, each containing one of each
type. Between two successive $\alpha$-incidences there are at most
two $\beta$-incidences. Hence the three $\beta$-incidences cannot lie
in one interval between successive $\alpha$-incidences. Four of the
incidences therefore alternate, contrary to the disk observation.
An interchange, followed by a compatible permutation in $R$, is
therefore possible.

The six edges used by $R$ exhaust the attachments at the three boundary
vertices. Every other component of $G-A$ attaches only to the fourth
vertex, and has at most two forbidden pairs. It can be permuted
independently by Lemma~\ref{lem:permutation}. If no component initially
violated Hall's condition, independent permutations already suffice.
All interchanges and permutations fix color $5$.
\end{proof}

\begin{lemma}\label{lem:fourwheel}
Suppose $G[A]$ consists of an induced cycle $v_0v_1v_2v_3v_0$ and a
vertex $h$ adjacent to all four cycle vertices. If $d_G(v)=5$ for every
$v\in A$, then every proper five-coloring of $G-A$ extends to $G$
without a new fifth-colored vertex.
\end{lemma}

\begin{proof}
Let $F$ be the existing fifth color class. If a vertex of $A$ has a
neighbor in $F$, then it has degree at most four in $G-F$. Since $G[A]$
is connected and every vertex of $A$ has degree at most five in $G-F$,
we may delete all of $A$, starting at this vertex and following a
spanning tree: each later vertex has a previously deleted neighbor and
therefore has current degree at most four. Reverse this sequence using
Lemma~\ref{lem:lowdegree}, and restore $F$. We may therefore suppose
that every neighbor of $A$ outside $A$ has an ordinary color.

Each component of $G-A$ lies either in one of the four triangular
faces $hv_iv_{i+1}$, with subscripts modulo four, or in the face bounded
by the rim. Temporarily omit the components in the triangular faces.
After the wheel has been colored, each such component has at most
$1+2+2=5$ forbidden pairs, at most three in a row and at most two in
a column. Lemma~\ref{lem:permutation} will therefore restore it.

For each $i$, let $L_i$ be the ordinary colors absent from the neighbors
of $v_i$ in the rim face. Since $v_i$ has two neighbors outside $A$,
$|L_i|\ge2$. If $L_i\cap L_{i+2}\ne\varnothing$, use a common color
on $v_i,v_{i+2}$. Each of the other two, nonadjacent rim vertices has
an available color different from this common color. The rim then
uses at most three colors, and the remaining color is available at $h$.

It remains to treat $L_0\cap L_2=L_1\cap L_3=\varnothing$.
All four lists have size two, and opposite lists are complementary.
After renaming colors and reversing or rotating the rim, the lists are
one of
\[
 (L_0,L_1,L_2,L_3)
 = (12,12,34,34)\quad\hbox{or}\quad(12,13,34,24),
\]
where, for example, $12$ denotes $\{1,2\}$. Indeed, normalize
$L_0=12$ and $L_2=34$. If $L_1$ equals one of these lists, the first
case follows; otherwise it contains one color from each, and the
second case follows. Each rim vertex has exactly two attachment edges
in the rim face, whose colors are the complement of its list.

In the first case consider the two complementary color pairs
$13,24$; in the second case consider $14,23$. Each rim vertex has
exactly one attachment of each pair. In either pair, the attachments
at opposite rim vertices have opposite colors. If the attachments of
an opposite pair of rim vertices belong to different components of
one of these two-colored subgraphs, interchange its two colors in
the component containing one attachment. Their lists then have a
common color, and the preceding construction applies.

Suppose this is impossible. For either color pair, the attachments at
$v_0,v_2$ belong to one connected component, and those at $v_1,v_3$
belong to one connected component. These two components must coincide,
since otherwise their attachments alternate on the rim. Thus all four
attachments of each color pair lie in one connected component. The
components for the two complementary color pairs are disjoint. Their
attachments occur in four successive pairs on the rim boundary, each
containing one attachment of each component. As in the proof of
Lemma~\ref{lem:k4zero}, some four attachments alternate. This is a
contradiction. We can therefore color the rim with at most three
ordinary colors and then color $h$ with the unused ordinary color.
Restore the triangular-face components by independent compatible
permutations. No operation changes a vertex of $F$.
\end{proof}

\section{An unavoidable extension}\label{sec:blocks}

We use the local configurations of Inoue, Kawarabayashi and Miyashita
\cite{IKM}. References to their lemma and figure numbers below refer to
the arXiv version. A configuration specifies required edges, their cyclic
orders, and upper bounds on the degrees of its vertices. Extra edges
between these vertices are allowed when applying a degree deletion
certificate.

\begin{lemma}\label{lem:block}
Every simple plane graph $G$ of minimum degree at least five contains a
connected induced subgraph $H$ with the following properties. Every proper
five-coloring of $G-V(H)$ extends to a proper five-coloring of $G$, after
changes involving only the first four colors outside $H$, with at most one
vertex of $H$ colored $5$. Moreover, either $|V(H)|\geq 6$, or
$|V(H)|=5$ and $|E(H)|\leq 6$.
\end{lemma}

\begin{proof}
Add edges to $G$, without adding vertices, until a simple plane
triangulation $T$ is obtained. We first find a configuration in $T$ and
then prove that its extension remains valid in $G$.

The six-vertex configurations in \cite[Lemmas 3.5--3.9 and Figures
5--9]{IKM} will be used with their stated degree upper bounds. Their
proofs provide the following certificates. Try specified vertices in
order for color $5$. If a trial succeeds, remove that vertex. Each
earlier failed trial has a neighbor of color $5$ outside the
configuration. After those outside vertices are omitted, the remaining
configuration can be deleted in an order in which every current degree
is at most four. The same conclusion holds if all trials fail. Reversing
this deletion order, using the ordinary four-color extension at vertices
of degree at most four, proves the required extension. In particular,
the original vertices of color $5$ are unchanged.

We record precisely why these certificates allow extra edges. Suppose
that $R$ is the required-edge graph and $D(v)$ is the stated degree bound.
If $X$ has already been deleted and an earlier trial at $v$ failed, then
the degree available for ordinary coloring is at most
$D(v)-|N_R(v)\cap X|-1$; without such a failure the final term is omitted.
Every deletion in the cited certificate has this upper bound at most
four. If the required edges occur in $T$ and $d_T(v)\leq D(v)$, then
\[
 d_T(v)-|N_T(v)\cap X|
 \leq D(v)-|N_R(v)\cap X|.
\]
Thus extra edges within the selected vertex set do not invalidate the
certificate. This is the degree-certificate form of the monotonicity
used in \cite[Lemma 3.3]{IKM}; the isomorphism assumption in the statement
of that lemma is not needed for this comparison of certificates.

In the following deletion arguments, the effective degree is the degree
after omitting the vertices colored $5$ and those already deleted.

We also use \cite[Lemma 3.10]{IKM}: a vertex of degree $d\geq 8$ together
with $d-3$ of its degree-five neighbors admits an extension with at most
one new vertex of color $5$. This configuration has $d-2\geq 6$ vertices.
Its proof also changes only the first four colors of the exterior.

Three additional configurations are needed. A nonfacial triangle in $T$
has degree sum at least $18$, by \cite[Lemma 4.2]{IKM}, since $T$ has no
vertex of degree three. Consequently, adjacent degree-five neighbors of
a degree-seven vertex are consecutive in its cyclic order.

First, let $y$ have degree seven and let four selected degree-five
neighbors induce a graph other than a four-vertex path. Their edges are
exactly the corresponding edges of the seven-cycle around $y$. They
therefore span at most two edges, and the induced graph on these four
vertices and $y$ has at most six edges. The four selected positions
cannot be independent in a seven-cycle, so one of their components $C$
has at least two vertices. If $y$ has no exterior neighbor of color $5$,
color $y$ with $5$ and delete the four degree-five neighbors. Otherwise,
choose $s\in V(C)$. Color $s$ with $5$ if this is permitted; if it is
not, $s$ already has an exterior neighbor of color $5$. In either case,
all vertices of $C$ can be deleted successively at effective degree at
most four. The effective degree of $y$ is then at most
$7-|V(C)|-1\leq 4$. Delete $y$ and then the other selected neighbors.
This proves the required extension for this five-vertex configuration.

For the other two configurations, let $x$ have degree nine, with
neighbors $u_0,\ldots,u_8$ in cyclic order; indices are taken modulo nine.
Assume that the degree-five neighbors include all vertices in one of
the following two sets:
\[
 \{u_0,u_1,u_2,u_5,u_6\},
 \qquad
 \{u_0,u_2,u_4,u_5,u_8\}.
\]
The first configuration also occurs in the analysis of
\cite[Section~4.3.5(b)]{IKM}; we include its extension argument
because it is outside the stated parameters of their Lemma~3.10.
In the first case the selected vertices contain the paths
$u_0u_1u_2$ and $u_5u_6$. In the second case they contain the edges
$u_8u_0$ and $u_4u_5$, together with $u_2$. Additional edges are harmless;
the displayed paths need not be components of the induced graph.
If $x$ has no exterior neighbor of color $5$, color $x$ with $5$.
Otherwise, such a neighbor is one of $u_3,u_4,u_7,u_8$ in the first
case, and one of $u_1,u_3,u_6,u_7$ in the second case. Each possible
neighbor is adjacent to a vertex of one of the two displayed paths or
edges. That path or edge can therefore be deleted without a new use of
color $5$. In the other path or edge, select a vertex and either color
it with $5$ or use its existing exterior neighbor of color $5$ to start
the same deletion. The effective degree of $x$ is then at most
$9-5-1=3$ in the first case and $9-4-1=4$ in the second. Delete $x$;
in the second case $u_2$ can now also be deleted. Both configurations
have six vertices and satisfy the required extension property.

We prove that at least one of these configurations occurs in $T$.
Suppose otherwise. Assign each vertex $v$ initial charge $6-d_T(v)$.
Euler's formula implies that the total charge is $12$. A degree-five
vertex sends $1/3$ to each degree-seven neighbor and $1/2$ to each
degree-eight neighbor. If it has $q_7,q_8,q_9$ neighbors of degrees
$7$, $8$, and at least $9$, respectively, and $q_9>0$, it sends
\[
 \max\left\{\frac13,
 \frac{1-q_7/3-q_8/2}{q_9}\right\}
\]
to each neighbor of degree at least nine. Finally, a degree-seven
vertex whose four degree-five neighbors form a path returns $1/6$ to
each endpoint of that path. There are no other transfers. In
particular, a degree-seven vertex sends no charge to a vertex of
degree at least nine.

\medskip\noindent\textbf{Vertices of degrees five to eight.}
Consider a degree-five vertex $v$. If $q_9>0$, its total outgoing
charge is at least one. If $q_9=0$, the absence of
\cite[Lemma 3.5]{IKM} implies that $q_8\geq 2$ or $q_7+q_8\geq 3$:
otherwise the five neighbor degrees are bounded, after reordering,
by $(8,7,6,6,6)$. In both alternatives the outgoing charge is again
at least one.

If $v$ receives a return of $1/6$, the local argument of
\cite[Lemma 4.4]{IKM} applies without change: $v$ has four neighbors
of degree at least seven, at least two of which have degree at least
eight. That argument uses only the absence of the configurations in
\cite[Lemma 3.7]{IKM}. Hence $v$ sends at least $4/3$ and receives
at most $2(1/6)=1/3$. Its final charge is at most zero. A degree-six
vertex neither sends nor receives charge and also finishes with zero.

Let $v$ have degree seven and let $m$ be its number of degree-five
neighbors. If $m\leq 3$, its final charge is at most $-1+m/3\leq 0$.
If $m\geq 5$, five selected positions in the seven-cycle contain
three consecutive positions: the two unselected positions leave at
most two selected runs, one of length at least three. The middle
vertex of such a run can play the degree-eight role in
\cite[Lemma 3.6]{IKM}, and the other four selected degree-five
neighbors complete that configuration. This is excluded. If $m=4$,
the five-vertex configuration above implies that these neighbors form
a path. The final charge is exactly $-1+4/3-2(1/6)=0$.
For a degree-eight vertex, five degree-five neighbors would yield
\cite[Lemma 3.10]{IKM}. It thus receives at most $4(1/2)=2$ and has
nonpositive final charge.

\medskip\noindent\textbf{Vertices of degree at least nine.}
Fix a vertex $x$ of degree $d\geq 9$ and list its neighbors as
$u_0,\ldots,u_{d-1}$ in cyclic order. Let $c_i$ be the charge sent
from $u_i$ to $x$, with $c_i=0$ when $d_T(u_i)\ne 5$. For a
degree-five neighbor, the transfer rule has the following values:
\[
\begin{array}{c|c}
\text{neighbors of $u_i$ of degree at least seven other than $x$}
 &c_i\\ \hline
\text{none}&1\\
\text{exactly one, of degree seven}&2/3\\
\text{exactly one, of degree at least eight}&1/2\\
\text{at least two}&1/3
\end{array}
\]
For the last row, $q_7+q_8+q_9\geq 3$, so
$q_7/3+q_8/2+q_9/3\geq 1$ and the maximum in the transfer rule
is $1/3$. We use two local estimates.

If $u_i$ and $u_{i+2}$ both have degree five, then
\[
 c_i\leq \frac12,
 \qquad c_{i+2}\leq \frac12.
\]
These individual bounds are proved in the proof of
\cite[Lemma 4.7]{IKM}: a value at least $2/3$ produces one of the
configurations in \cite[Lemma 3.8 and Figure 8]{IKM}. The rule for
transfers from degree-five vertices is the same here.

If $u_i$ and $u_{i+1}$ both have degree five, then
$c_i+c_{i+1}\leq 4/3$. Indeed, a larger sum requires one value to be
$1$ and the other to exceed $1/3$. Denote the corresponding vertices
by $a,b$, with $a$ sending $1$. Their rotations, apart from reversal,
are
\[
 a:\ x,p,q,r,b,
 \qquad b:\ x,a,r,s,t.
\]
The first transfer implies $d_T(p),d_T(q),d_T(r)\leq 6$; the second
implies that $d_T(s)\leq 6$ or $d_T(t)\leq 6$. In the first case
$\{a,b,p,q,r,s\}$ contains the left configuration of
\cite[Figure 9]{IKM}; in the second case
$\{a,b,p,q,r,t\}$ contains the right one. The vertices required in
these drawings are distinct by \cite[Lemma 4.3]{IKM}. Their
reducibility follows from \cite[Lemma 3.9]{IKM}, a contradiction.

Let $m$ be the number of degree-five neighbors of $x$. For $d=9$,
the cases $m\leq 3$ and $m\geq 6$ are settled by
$\sum_i c_i\leq m\leq 3$ and \cite[Lemma 3.10]{IKM}, respectively.
Suppose that $m=4$. If two selected positions differ by two, their
total transfer is at most one and $\sum_i c_i\leq 1+1+1=3$.
Otherwise, the selected positions form an independent four-set in
the cycle with order
\[
 0,2,4,6,8,1,3,5,7.
\]
The four gaps between consecutive selected positions contain five
unselected positions. Each gap is nonempty, so their lengths are
$2,1,1,1$. Up to rotation and reversal the selected indices in the
original order are therefore $\{0,3,4,8\}$. The adjacent-pair
estimate implies
$\sum_i c_i=(c_8+c_0)+(c_3+c_4)\leq 8/3$.

Now let $d=9$ and $m=5$. If the selected vertices of the displayed
cycle contain two disjoint edges, then $\sum_i c_i\leq 1+1+1=3$.
Otherwise there is exactly one selected run of length greater than
one, and its length is two or three. Indeed, an independent set has
at most four vertices, two distinct nontrivial runs provide two
disjoint edges, and a run of length at least four also provides two
disjoint edges. A run of length two is accompanied by three
singleton runs and four gaps of length one. A run of length three
is accompanied by two singleton runs and three gaps of lengths
$2,1,1$. The gap of length two is either between the singleton
runs or next to the run of length three. Thus, up to rotation and
reversal, the original indices are precisely
\[
 \{0,1,2,5,6\},\qquad
 \{0,2,3,4,8\},\qquad
 \{0,2,4,5,8\}.
\]
The first and third sets yield the two six-vertex configurations above.
For the middle set, the distance-two estimate gives
$c_0,c_2,c_4\leq 1/2$, and the adjacent-pair estimate gives
$c_8+c_0\leq 4/3$. If $c_3\leq 2/3$, then
$c_2+c_3+c_4\leq 5/3$. If $c_3=1$, the adjacent-pair estimate
instead gives $c_2,c_4\leq 1/3$, with the same conclusion. Therefore
$\sum_i c_i\leq 4/3+5/3=3=d-6$.

It remains to consider $d\geq 10$. If $m\leq d-6$, then
$\sum_i c_i\leq m\leq d-6$; if $m\geq d-3$, apply
\cite[Lemma 3.10]{IKM}. Join two positions when their indices differ
by two modulo $d$, and call the resulting graph $Q$. It is a cycle
of length $d$ when $d$ is odd, and two disjoint cycles of length
$d/2$ when $d$ is even. Thus $Q$ is triangle-free. Its independence number $\alpha(Q)$, the
maximum size of an independent vertex set, satisfies
\[
 \alpha(Q)=
 \begin{cases}
 \lfloor d/2\rfloor,&d\text{ odd},\\
 2\lfloor d/4\rfloor,&d\text{ even},
 \end{cases}
 \qquad \alpha(Q)<d-5.
\]
If $m=d-5$, two selected positions are adjacent in $Q$, so
$\sum_i c_i\leq m-1=d-6$. If $m=d-4$, the selected positions
contain two disjoint edges of $Q$. To see this, suppose there were
no such pair. A triangle-free graph with at least one edge and no
two disjoint edges has a vertex incident with every edge: choose an
edge $ab$; any edge not incident with $a$ must be incident with $b$,
and an edge at each of $a,b$ with distinct other endpoints would be
disjoint, while equal other endpoints would form a triangle.
Deleting the common vertex would leave an independent set of size
at least $m-1=d-5$, contrary to the displayed bound. Applying the
distance-two estimate to the two disjoint edges gives
$\sum_i c_i\leq m-2=d-6$.

Every vertex of $T$ has now been shown to have nonpositive final
charge. This contradicts the total charge $12$, and proves that one
of the listed configurations occurs.

We finish by transferring the extension to $G$. For the configurations
of \cite[Lemmas 3.5--3.9]{IKM}, use the same trial sequence, but test
color $5$ against actual neighbors in $G$. A failed trial consequently
supplies an actual exterior neighbor of color $5$. For every previously
deleted set $X$,
\[
 d_G(v)-|N_G(v)\cap X|
 \leq d_T(v)-|N_T(v)\cap X|.
\]
Together with the certificate comparison at the start of the proof,
this verifies every subsequent degree-four deletion. Missing required
edges cause no difficulty: their absence has already reduced the
left-hand degree by the same amount. The coloring of $G-V(H)$ is
never required to be proper in $T-V(H)$.

For \cite[Lemma 3.10]{IKM} and the three additional configurations, every
specified degree-five vertex $u$ satisfies
$5\leq d_G(u)\leq d_T(u)=5$. All its incident edges in $T$ are
therefore edges of $G$. In particular, the selected low-degree paths,
their edges to the center, and their edges to any exterior neighbor of
color $5$ remain present. The deletion arguments above, and that in
\cite[Lemma 3.10]{IKM}, apply unchanged; any missing edge at the
center only reduces its degree.

Finally, the selected vertex set is connected in $G$. For
\cite[Figure 5]{IKM}, the degree-five center and its five incident
edges span it. For \cite[Figure 6]{IKM}, the center is joined to the
four degree-five vertices, and the remaining vertex is joined to
two of them. For \cite[Figure 7]{IKM}, the center is joined to the
four degree-five vertices of the path, and the sixth vertex is
joined to an endpoint. For \cite[Figure 8]{IKM}, the degree-five
center is joined to the four displayed neighbors, and the other
degree-five vertex is joined to one of those neighbors. For
\cite[Figure 9]{IKM}, the two degree-five vertices are adjacent and
every other selected vertex is adjacent to at least one of them.
All these spanning edges have a degree-five endpoint and hence
remain in $G$. The other configurations are spanned by their
degree-five spokes. Taking $H$ to be the subgraph of $G$ induced by
the selected vertices proves connectivity and all the required
extension properties. The sole five-vertex configuration has at
most six edges already in $T$, and thus also in $G$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:vertexproof}

We first prove the three local reductions needed when the potential decreases by less than nine.

\begin{lemma}\label{lem:triangle2}
Let $X\subseteq V(G)$ induce a triangulation on $h\geq6$ vertices.
Suppose that $d_G(v)\geq5$ for every $v\in X$ and that
$\sum_{v\in X}(d_G(v)-5)\leq2$. There is a nonempty set
$Z\subseteq X$ such that every proper five-coloring of $G-Z$ extends
to $G$ without a new fifth-colored vertex.
\end{lemma}

\begin{proof}
Let $B=G[X]$ and $x=\sum_{v\in X}(d_G(v)-5)$. Since
$|E(B)|=3h-6$, the number of edges from $X$ to its complement is
$12+x-h$. In particular, $h\leq14$.

First suppose that $d_G(v)=7$ and $d_B(v)=3$ for some $v\in X$.
All other vertices of $X$ have degree five in $G$. The graph $B-v$
is a triangulation, and the four edges from $v$ to $G-X$ imply
$14-h\geq4$. Thus $5\leq|X\setminus\{v\}|\leq9$.
Lemma~\ref{lem:triangle} applies to $Z=X\setminus\{v\}$.
This choice of $Z$ depends only on $G$ and $X$.

We may therefore assume that no such vertex exists. As
$d_B(v)\geq3$ and $d_G(v)\leq7$, every vertex of $X$ has at most
three neighbors outside $X$. Franklin's theorem supplies a
four-coloring of $B$. For each facial triangle $F$, the planar edge
bound on the graph $B-V(F)$, which has at least three vertices, gives
\[
 \sum_{v\in V(F)}d_B(v)
 =|E(B)|-|E(B-V(F))|+3
 \geq(3h-6)-(3h-15)+3=12.
\]
Hence at most $15+x-12\leq5$ edges leave $X$ at $F$.

Consider any proper five-coloring of $G-X$. Every component of $G-X$
lies in one face of $B$. Its forbidden-pair matrix has at most five
pairs. Its rows have at most three pairs, because its boundary
triangle uses three colors, and its columns have at most three pairs,
because each boundary vertex has at most three outside neighbors.
Lemma~\ref{lem:permutation} supplies a compatible permutation in
each component. These permutations preserve all vertices of color
$5$, so $Z=X$ has the required property.
\end{proof}

\begin{lemma}\label{lem:quadrilateral}
Let $X\subseteq V(G)$, where $h=|X|\geq6$, and suppose that $G[X]$
is connected and has $3h-7$ edges. Suppose also that $d_G(v)\geq5$
for every $v\in X$ and that
$\sum_{v\in X}(d_G(v)-5)\leq1$. There is a nonempty set
$Z\subseteq X$ such that every proper five-coloring of $G-Z$ extends
to $G$ without a new fifth-colored vertex.
\end{lemma}

\begin{proof}
Let $B=G[X]$ and $x=\sum_{v\in X}(d_G(v)-5)$. The number of
edges from $X$ to its complement is $14+x-h$, so $h\leq15$.
A connected simple planar graph on $n\geq4$ vertices with a cutvertex
has at most $3n-8$ edges. Indeed, split it at a cutvertex into two
graphs of orders $r,s\geq2$, with $r+s=n+1$ and $r\geq3$.
Their edge numbers are at most $3r-6$ and $3s-5$, respectively;
their sum is at most $3n-8$. Thus $B$ is $2$-connected.
Euler's formula now yields
$\sum_F(|V(\partial F)|-3)=3h-6-|E(B)|=1$.
Consequently, exactly one face has a quadrilateral boundary $Q$,
and every other face is triangular.

We prove the lemma by induction on $h$. If $d_B(v)=2$, then $B-v$
is a triangulation on $h-1\geq5$ vertices. At least three edges
leave $X$ at $v$, so $14+x-h\geq3$ and $h-1\leq11$.
Lemma~\ref{lem:triangle} applies to $Z=X\setminus\{v\}$.
Suppose next that $h\geq7$ and $d_B(v)=3$. Since $B$ is
$2$-connected, $B-v$ is connected; it has $h-1\geq6$ vertices
and $3(h-1)-7$ edges. Its vertices still have degree at least five
in $G$, and their total degree excess is at most one. The induction
hypothesis supplies the required nonempty subset of
$X\setminus\{v\}$. In both reductions, induction is applied to the
smaller vertex set in the same ambient graph $G$.

Henceforth $\delta(B)\geq3$. We first dispose of all triangular
faces, independently of the eventual four-coloring of $B$. For
each facial triangle $F$,
\[
 \sum_{v\in V(F)}d_B(v)
 =|E(B)|-|E(B-V(F))|+3
 \geq(3h-7)-(3h-15)+3=11.
\]
There are therefore at most $16-11=5$ outside edges at $F$,
and at most three at any one vertex of $F$. Every component in
this face admits a compatible permutation by
Lemma~\ref{lem:permutation}. It remains to treat components in $Q$.

If $\delta(B)\geq4$, add a new vertex in $Q$ adjacent to its four
boundary vertices. The resulting simple planar graph has at most
$16$ vertices. A four-coloring supplied by Franklin's theorem
restricts to a four-coloring of $B$ in which $Q$ uses at most three
colors. Every vertex of $Q$ has at most one outside neighbor,
except possibly one vertex with at most two. Thus at most five
outside edges meet $Q$. A color occurs on at most two vertices of
the quadrilateral, so each forbidden column has at most three pairs.
Each row also has at most three pairs. Apply
Lemma~\ref{lem:permutation} in every component in $Q$, and then in
the triangular faces. Here $Z=X$.

Only $h=6$ remains. We classify $B$ directly. At least one diagonal
of $Q$ is absent: both diagonals cannot lie on the other side of the
same facial cycle. Add an absent diagonal to obtain a six-vertex
triangulation $T$. If $T$ has no vertex of degree three, its degree
sum $24$ implies that every degree is four. Its complement is then
a perfect matching, so $T$ is the octahedron. Otherwise, deleting a
degree-three vertex leaves the five-vertex triangulation $K_5-e$.
All six faces of $K_5-e$ are equivalent: one may freely permute its
three degree-four vertices and interchange its two degree-three
vertices. Inserting a vertex into a face therefore yields one graph
up to isomorphism. Denote it by $T_0$; it consists of a path
$a b c d$ and two adjacent vertices $p,q$, each joined to all four
path vertices.

The edge orbits of $T_0$ have representatives $pq$, $pb$, $pa$,
$ab$, and $bc$. Their endpoint-degree pairs are, respectively,
$(5,5)$, $(5,4)$, $(5,3)$, $(3,4)$, and $(4,4)$; interchanging
$p,q$ and reversing the path proves transitivity within each class.
Deleting $pa$ or $ab$ creates a degree-two vertex, already excluded.
Deleting any edge of the octahedron produces a graph isomorphic to
$T_0-pq$: both complements consist of a four-vertex path and one
disjoint edge. The possibilities, with the outside-edge counts when
all vertices have degree five in $G$, are therefore
\[
\begin{array}{c|c|c}
B&Q&\text{outside-edge counts along }Q\\ \hline
T_0-pq&p a q d p&(1,2,1,2)\\
T_0-pb&p a b c p&(1,2,2,1)\\
T_0-bc&b p c q b&(2,0,2,0)
\end{array}
\]
If a vertex has degree six in $G$, its count increases by one.
There is at most one such vertex; denote it by $z$ when it exists.

We will use the following direct Hall checks. If the fourth boundary
color is absent, every row has at most three forbidden pairs.
For column bounds $(3,2,1)$, no Hall failure is possible: two rows
would require three columns of size at least two, and three rows
would require two columns of size at least three. For bounds
$(2,2,2)$ or any ordering of $(3,2,2)$, the only possible failure
has two rows forbidden in all three used columns. These observations,
together with the absence of a full column, follow from the same
inequality $r(5-r)$ used in Lemma~\ref{lem:permutation}.

Identifying either nonadjacent opposite pair in $Q$, across the
face, and suppressing parallel edges produces a simple planar graph
on five vertices. Its four-coloring lifts to $B$. If an unmerged
opposite pair has the same color and one of its vertices has degree
three in $B$, that vertex can be recolored to separate the pair:
its two neighbors on $Q$ have one color, and its third neighbor adds
at most one more. At least two colors are available there. Thus the
lifted coloring can be chosen to use exactly three colors on $Q$
whenever this operation is used below.

Suppose first that $B=T_0-pq$. Identify $p,q$ and separate $a,d$
if necessary; both $a,d$ have degree three in $B$. The three used
columns have bounds $(2,2,2)$, with at most one bound increased by
one. If every component in $Q$ admits a compatible permutation,
the proof is complete. Otherwise a component $R$ has a two-row
Hall failure, with old colors $\alpha,\beta$ forbidden in all
three columns. In particular, each of $a,d$ has an outside neighbor
of each of these colors in $R$, and the pair $p,q$ has an outside
neighbor of each color in $R$. These requirements use six distinct
outside edges. Since at most seven outside edges meet $Q$, every
other component in this face has at most one attachment.

Now identify $a,d$ instead and lift a new four-coloring. Their
common boundary color forbids at most the two old colors
$\alpha,\beta$, with at most one additional color if the
degree-six vertex belongs to $\{a,d\}$. The total outside-edge
count at $p,q$ is two, with an increase of one only if the
degree-six vertex belongs to $\{p,q\}$. At most one of these
two bounds increases. Consequently, the new matrix
for $R$ has at most five pairs and at most three in each column,
whether $p,q$ have equal or different colors. There are at most
three pairs in a row, since $a,d$ have equal colors. Apply
Lemma~\ref{lem:permutation}. Every other component in $Q$ has at
most one forbidden pair, and the triangular-face components were
already covered. This proves the assertion for the first type.

Suppose next that $B=T_0-pb$. If $z=a$ or $z=b$, then
$\{p,q,c,d\}$ induces a $K_4$ whose vertices all have degree five
in $G$. Lemma~\ref{lem:k4zero} supplies the required set $Z$.
If $z$ is absent or belongs to $\{q,d\}$, identify $p,b$ and
separate $a,c$ at the degree-three vertex $a$ if necessary.
The column bounds are $(3,2,1)$, so every component in $Q$ admits
a compatible permutation.

The remaining possibilities are $z=p$ and $z=c$. The automorphism
interchanging $p,c$ and $a,b$, while fixing $q,d$, exchanges them,
so assume $z=p$. Identify $a,c$ and separate $p,b$ at the
degree-three vertex $b$ if necessary. The column bounds are
$(3,2,2)$. If Hall fails for a component $R$, its two failed rows
have colors $\alpha,\beta$. Both outside edges at $p$, and both
at $b$, belong to $R$ and have outside colors $\alpha,\beta$.
At least two of the three outside edges at $a,c$ also belong to
$R$. Identify $p,b$ instead and lift a new four-coloring.
The common color at $p,b$ now forbids at most two pairs. The total
outside-edge count at $a,c$ is three. Thus the matrix for $R$
has at most five pairs, at most three in a column, and at most three
in a row. Lemma~\ref{lem:permutation} applies. At most one outside
edge at $Q$ belongs to another component, so all other components
in this face also admit compatible permutations. The triangular
faces complete this case.

Finally suppose that $B=T_0-bc$. For each of $b,c$, exclude the
ordinary colors already used by all its neighbors in $G-X$.
Each has at least two available colors, except that one may have
only one available color if it is $z$. Hence distinct available
colors can be chosen for $b,c$: color the vertex with the smaller
available set first, and the other still has a choice.
Use the other two ordinary colors on $p,q$. If one of them is $z$,
it has just one outside neighbor, so one of these two colors avoids
that neighbor; choose this color there and the remaining color at
the other hub. If neither is $z$, both have no outside neighbor.
Color $a$ as $c$ and $d$ as $b$. Every edge of $B$ is now properly
colored, as is every edge from $Q$ to $G-X$. Compatible permutations
in the triangular-face components finish the coloring.

All direct extensions above use $Z=X$ and keep every outside
fifth-colored vertex fixed. Every use of a proper subset supplied
a set $Z$ before the coloring of $G-Z$ was chosen. This proves the
stated assertion and completes the induction.
\end{proof}

\begin{lemma}\label{lem:facecentres}
Let $G[A]$ be a $2$-connected plane graph with minimum degree at least
four, and suppose that $d_G(v)=5$ for every $v\in A$. Suppose also that
every face boundary of $G[A]$ has length at most five. If adding a new
vertex adjacent to all boundary vertices inside each nontriangular
face produces a graph of order at most $18$, then every proper
five-coloring of $G-A$ extends to $G$ without a new fifth-colored
vertex.
\end{lemma}

\begin{proof}
The augmented graph is simple and planar, so Franklin's theorem
\cite{Franklin} supplies a proper coloring with the ordinary colors.
Restrict this coloring to $A$. Every face boundary of $G[A]$ uses at
most three colors: for a nontriangular face, its added vertex excludes
one color from the boundary. Since $G[A]$ is $2$-connected, each face
boundary is a cycle. A color occurs at most twice on a cycle of length
at most five. Moreover, each vertex of $A$ has at most one neighbor
outside $A$.

A component of $G-A$ lies in one face of $G[A]$. Its forbidden-pair
matrix has at most five entries, at most three in a row and at most
two in a column. Apply Lemma~\ref{lem:permutation} independently to
every component, fixing color $5$.
\end{proof}

\begin{lemma}\label{lem:sixvertices}
Suppose $G[A]$ is a connected plane graph on six vertices with ten
edges and minimum degree at least three, and $d_G(v)=5$ for every
$v\in A$. Every proper five-coloring of $G-A$ extends to $G$ without
a new fifth-colored vertex.
\end{lemma}

\begin{proof}
First, $G[A]$ is $2$-connected. A split at a cut vertex into two
parts of orders $r,s\ge3$, with $r+s=7$, would give at most
$(3r-6)+(3s-6)=9$ edges. A part of order two would instead yield
a vertex of degree one, contrary to the minimum degree.
The degree sum is $20$, so the degree sequence of $G[A]$ is either
$(5,3,3,3,3,3)$ or $(4,4,3,3,3,3)$. In the first case, deleting the
degree-five vertex leaves a simple $2$-regular graph on five vertices,
which is a $5$-cycle. Lemma~\ref{lem:fivewheel} applies.

Consider the second case, and denote the degree-four vertices by
$u,v$. Suppose first that $uv\notin E(G[A])$. Both $u$ and $v$ are
adjacent to the other four vertices, whose remaining edges form a
matching. Denote these edges by $ab,cd$. The only triangles are
$uab,vab,ucd,vcd$, and each bounds a face: in each case the graph induced by the
other three vertices is connected, so it lies on one side of the
triangle. Euler's formula gives six faces. The other two are not
triangular and their boundary lengths sum to $20-4\cdot3=8$, so both
are quadrilaterals. After interchanging
$c,d$ if necessary, their boundaries are
$Q_1=(a,u,c,v)$ and $Q_2=(b,u,d,v)$.

Start with the ordinary coloring $\varphi$ defined by
\[
 \varphi(u)=\varphi(v)=1,\qquad
 \varphi(a)=\varphi(d)=2,\qquad
 \varphi(b)=\varphi(c)=3.
\]
A component in a triangular face has at most $1+2+2=5$
forbidden pairs, at most three in a row and at most two in a column,
so Lemma~\ref{lem:permutation} applies. For either quadrilateral, each
of its three used color columns has at most two forbidden pairs, and
there are at most six in total. The only possible failure of Hall's
condition is therefore two rows forbidden in all three used columns.

Suppose a component $R$ in $Q_1$ has this failure, with rows
$\alpha,\beta$. It uses all six attachment edges of $Q_1$. The two
neighbors of each of $a,c$ in $R$ have colors $\alpha,\beta$; the
unique outside neighbors of $u,v$ have distinct colors
$\alpha,\beta$. Interchange the names $u,v$ if necessary so that
their outside neighbors have colors $\alpha,\beta$, respectively.
For the other ordinary colors $\gamma,\delta$, recolor $A$ by
\[
 \varphi(u)=\beta,\quad \varphi(v)=\alpha,\quad
 \varphi(a)=\varphi(d)=\gamma,\quad
 \varphi(b)=\varphi(c)=\delta.
\]
All edges of $G[A]$ remain properly colored, and every edge to $R$
has differently colored ends. The outside edges at $u,v$ are exhausted
by $R$, so a component in $Q_2$ can attach only at $b,d$. These have
distinct colors and at most two outside edges each. Its matrix has
at most four entries and at most two in any row or column, so it has
a compatible permutation. Triangular-face components still satisfy
the preceding bounds. There is no other attachment in $Q_1$. A failure
in $Q_2$ is symmetric. If neither face has a failure, the initial
coloring and independent permutations suffice.

Now suppose $uv\in E(G[A])$. Each of $u,v$ misses exactly one of the
other four vertices. They cannot miss the same vertex $w$: then
$u,v,w$ are all adjacent to the other three vertices, giving a
$K_{3,3}$ subgraph. They therefore miss different vertices. Among the
four degree-three vertices, the degree sequence is $(2,2,1,1)$, so
their induced graph is a path. Label all six vertices $0,1,\ldots,5$
so that the edge set is
\[
 \{01,02,05,12,13,15,23,24,34,45\},
\]
where $1,2$ are the degree-four vertices. The only triangles are
$012,015,123,234$; each is facial, since deleting its vertices leaves
a connected graph. As above, the other two faces are quadrilaterals.
Following the remaining edge sides, their boundaries are
$Q_1=(0,2,4,5)$ and $Q_2=(1,3,4,5)$.

Initially use the colors
\[
 \varphi(1)=\varphi(4)=1,\qquad
 \varphi(2)=\varphi(5)=2,\qquad
 \varphi(0)=\varphi(3)=3.
\]
Every triangular-face component satisfies
Lemma~\ref{lem:permutation}, as before. In each quadrilateral, the
three used columns have respective capacities $3,2,2$: a capacity is
the number of outside edges incident with vertices of that color on
the face. Every row has at most three entries. A Hall violation by
three rows would require two columns with at least three entries
each, and a violation by one or four rows would require a full row
or column. Thus the only possible violation again consists of two
rows $\alpha,\beta$ forbidden in all three used columns.

Suppose a component $R$ in $Q_1$ has this violation. It uses both
outside edges at each of $0,4$, and the corresponding neighbor colors
are $\alpha,\beta$ at each vertex. The attachments from $2,5$ to
$R$ number at most three and include both colors $\alpha,\beta$.
Choose an ordinary color $\delta$ absent from those attachments;
then $\delta\notin\{\alpha,\beta\}$. Let $\gamma$ be the fourth
ordinary color. Recolor by
\[
 \varphi(0)=\varphi(4)=\gamma,\qquad
 \varphi(2)=\varphi(5)=\delta,\qquad
 \varphi(1)=\alpha,\quad\varphi(3)=\beta.
\]
The displayed edge list verifies properness inside $A$. Every edge
from $0$ or $4$ to $R$ has colors $\gamma$ and one of
$\alpha,\beta$; the choice of $\delta$ treats all edges from $2,5$
to $R$. Thus all attachments to $R$ are proper.

The component $R$ uses all outside edges at $4$, and at least one at
$5$, because $2$ has only one outside edge while the shared color
column requires the two distinct colors $\alpha,\beta$. In $Q_2$,
the remaining attachment capacities at $1,3,4,5$ are therefore at
most $1,2,0,1$, respectively. These vertices have four distinct
colors. Any component in $Q_2$ consequently has at most four forbidden
pairs, at most three in a row and at most two in a column.
Lemma~\ref{lem:permutation} applies. Any component other than $R$ in
$Q_1$ has at most one attachment: $R$ exhausts the edges at $0,4$
and uses at least two of the three outside edges at $2,5$.
The triangular-face components also retain the required bounds.
Finally, the automorphism $(0\ 3)(1\ 2)(4\ 5)$ exchanges $Q_1,Q_2$,
so a failure in $Q_2$ is treated in the same way. All permutations
fix color $5$.
\end{proof}

\begin{lemma}\label{lem:deficit2}
Let $A$ induce a connected plane graph of order $a\ge6$, with
$|E(G[A])|=3a-8$ and $d_G(v)=5$ for every $v\in A$. There is a
nonempty subset $Z\subseteq A$ such that every proper five-coloring
of $G-Z$ extends to $G$ without a new fifth-colored vertex.
\end{lemma}

\begin{proof}
We use induction on $a$, always keeping $G$ as the original ambient
graph. In particular, deleting a vertex from the set under
consideration does not alter its neighbors' degrees in $G$.
The number of edges from $A$ to its complement is
$5a-2(3a-8)=16-a$, so $a\le16$. If a vertex has degree $d$ in
$G[A]$, its $5-d$ outside edges also show that
$16-a\ge5-d$, or $a-1\le10+d$.

First let $a=6$. If $G[A]$ has a vertex $v$ of degree one, then
$G[A\setminus\{v\}]$ has five vertices and nine edges and is a
triangulation. Lemma~\ref{lem:triangle} applies to that set. If $v$
has degree two, then $G[A\setminus\{v\}]$ has five vertices and
eight edges, so it is $K_5$ with two edges deleted. If these two edges
share an end, the other four vertices induce $K_4$; if they are
disjoint, the five vertices induce a wheel with a four-vertex rim.
Apply Lemma~\ref{lem:k4zero} or Lemma~\ref{lem:fourwheel},
respectively. If the minimum degree is at least three,
Lemma~\ref{lem:sixvertices} applies to $A$ itself.

Suppose $a\ge7$, and let $v\in A$ have degree $d\le3$ in $G[A]$,
if such a vertex exists. For $B=A\setminus\{v\}$ and $b=a-1$,
\[
 |E(G[B])|=3b-5-d.
\]
This graph is connected. Indeed, a disconnected simple planar graph
of order $b\ge6$ has at most $3b-9$ edges: if a component has at least
three vertices, apply the bound $3r-6$ to that component and
$3s-3$ to its nonempty complement; if every component has order at
most two, there are at most $b/2\le3b-9$ edges.
If $d=1$, then $G[B]$ is a triangulation of order $b\le11$, and
Lemma~\ref{lem:triangle} applies. If $d=2$, apply
Lemma~\ref{lem:quadrilateral}, noting that $b\le12$. If $d=3$, apply the induction
hypothesis to $B$. In all three cases, the resulting nonempty subset
of $B$ has the assertion required in the original graph $G$.

It remains to consider $\delta(G[A])\ge4$. The graph $G[A]$ is
$2$-connected. Otherwise split it at a cut vertex into two connected
subgraphs of orders $r,s\ge2$, with $r+s=a+1$ and disjoint edge sets.
If $r,s\ge3$, the planar edge bound gives
\[
 |E(G[A])|\le(3r-6)+(3s-6)=3a-9,
\]
a contradiction. If one part has order two, its vertex other than
the cut vertex has degree one in $G[A]$, also a contradiction.

Euler's formula and the edge count now give, with $|\partial f|$
denoting the boundary length of a face $f$,
\[
 \sum_f\bigl(|\partial f|-3\bigr)=3a-6-|E(G[A])|=2.
\]
Thus the nontriangular faces consist of one pentagon or two
quadrilaterals. Since $a\le16$, adding one vertex in each nontriangular face gives a
simple planar graph on at most $18$ vertices. Lemma~\ref{lem:facecentres}
applies, with $Z=A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We prove the bound $\lfloor P(G)/9\rfloor$ by induction on $|V(G)|$.
The empty graph is immediate. If $G$ is disconnected, apply induction
to its components $G_1,\ldots,G_s$. Lemma~\ref{lem:potential} gives
\[
 \sum_{i=1}^s\left\lfloor\frac{P(G_i)}9\right\rfloor
 \leq\left\lfloor\frac{\sum_{i=1}^sP(G_i)}9\right\rfloor
 =\left\lfloor\frac{P(G)}9\right\rfloor.
\]
We may therefore assume that $G$ is connected. If $d_G(v)\leq4$,
apply induction to $G-v$ and then Lemma~\ref{lem:lowdegree}.
Its deletion leaves the potential unchanged and its restoration adds
no vertex of color $5$. Henceforth $\delta(G)\geq5$, so $K(G)=G$.

Let $H$ be the vertex set of the subgraph supplied by
Lemma~\ref{lem:block}. Delete $H$ and then repeatedly delete vertices
of current degree at most four. The remaining graph is $K=K(G-H)$.
Let $A=V(G)\setminus V(K)$, $a=|A|$, $e=|E(G[A])|$, and
$b=|E(A,V(K))|$. Define $x=\sum_{v\in A}(d_G(v)-5)$ and
$p=P(G)-P(K)$. Counting degrees and deleted edges gives
\[
 2e+b=5a+x,\qquad
 p=e+b-2a=3a+x-e,\qquad
 b=2p-a-x.
\]
These equalities also hold when $K$ is empty. Moreover, $G[A]$ is
connected: $G[H]$ is connected, and every subsequent deletion has an
already deleted neighbor, since its original degree is at least five
and its degree at deletion is at most four.

If $p\geq9$, color $K$ by induction. Restore $A\setminus H$ in
reverse deletion order by Lemma~\ref{lem:lowdegree}, and then extend
across $H$ by Lemma~\ref{lem:block}. At most one new vertex has color
$5$, and therefore
\[
 |C_5|\leq\left\lfloor\frac{P(K)}9\right\rfloor+1
 \leq\left\lfloor\frac{P(K)+p}9\right\rfloor
 =\left\lfloor\frac{P(G)}9\right\rfloor.
\]

Assume now that $p\leq8$. Lemma~\ref{lem:block} ensures $|H|\geq5$;
if $a=5$, then $A=H$, $e\leq6$, and $p=15+x-e\geq9$, a
contradiction. Thus $a\geq6$. Let $t=3a-6-e$. The planar edge bound
implies $t\geq0$, and the preceding identities imply
\[
 p=6+x+t,\qquad x+t\leq2,\qquad b=12+x+2t-a.
\]
Both $x$ and $t$ are nonnegative integers. The cases are therefore
\[
\begin{array}{c|c|c|c}
t&x&|E(G[A])|&\text{upper bound on }a\\ \hline
0&0,1,2&3a-6&12+x\\
1&0,1&3a-7&14+x\\
2&0&3a-8&16
\end{array}
\]
In the first row, $G[A]$ is a triangulation, so
Lemma~\ref{lem:triangle2} applies. In the second row,
Lemma~\ref{lem:quadrilateral} applies. In the third row, all vertices
of $A$ have degree five in $G$, so Lemma~\ref{lem:deficit2} applies.
In each case there is a nonempty $Z\subseteq A$ such that every
five-coloring of $G-Z$ extends without a new fifth-colored vertex.
Apply induction to $G-Z$ and perform this extension. By
Lemma~\ref{lem:potential},
\[
 |C_5|\leq\left\lfloor\frac{P(G-Z)}9\right\rfloor
 \leq\left\lfloor\frac{P(G)}9\right\rfloor.
\]
This completes the induction.

If $K(G)$ is empty, the fifth color class is empty. Otherwise, if
$K(G)$ has $c$ components, each component has at least six vertices,
and the planar edge bound yields
$P(G)\leq |V(K(G))|-6c\leq |V(G)|-6$.
Thus $|C_5|\leq |V(G)|/9$ for every $G$, and
$|C_5|\leq\lfloor(|V(G)|-6)/9\rfloor$ when $|V(G)|\geq6$.
\end{proof}

\section{The edge-coloring question}\label{sec:edges}

A cubic graph has degree three at every vertex. A $2$-factor is a
spanning subgraph in which every vertex has degree two. A graph is
bridgeless if deleting any one edge does not increase its number of
components; its girth is the length of a shortest cycle. Thus a
$2$-factor of a simple graph is a union of vertex-disjoint cycles.
The following proposition is an elementary consequence of Petersen's
theorem, rather than a new edge-coloring bound.

\begin{proposition}\label{prop:edges}
Every bridgeless cubic graph $G$ has a proper four-edge-coloring with
$|E_4|\le 2|E(G)|/9$. In particular, this holds for every
$2$-connected cubic planar graph.
\end{proposition}

\begin{proof}
Petersen's theorem \cite{Petersen} supplies a perfect matching $M$ in
each connected component of $G$. Each vertex has exactly one incident
edge in $M$, so $G-M$ is a $2$-factor. Color the edges of $M$ with
color $1$. On each even cycle of $G-M$, alternate colors $2$ and $3$.
On each odd cycle, select one edge and color it $4$; the remaining
edges form a path and can be colored alternately $2$ and $3$.
At the ends of the selected edge, the incident cycle edges have colors
$4$ and either $2$ or $3$. At every other vertex, the two incident
cycle edges have different colors $2$ and $3$. The matching edge has
color $1$ in both cases. This is therefore a proper edge-coloring.

If there are $q$ odd cycles, exactly $q$ edges have color $4$.
The cycles are vertex-disjoint and each has at least three vertices,
so $3q\le |V(G)|$. Since $2|E(G)|=3|V(G)|$,
\[
 |E_4|=q\le\frac{|V(G)|}{3}=\frac{2|E(G)|}{9}.
\]
A $2$-connected cubic graph has no bridge, so the final assertion
follows.
\end{proof}

\begin{corollary}[Consequence of Candr\'akov\'a and Luko\v tka]
Every $2$-connected cubic planar graph $G$ has a proper
four-edge-coloring with $|E_4|\le4|E(G)|/35$.
\end{corollary}

\begin{proof}
By \cite[Theorem~1]{CandrLuk}, a connected bridgeless cubic graph
other than the Petersen graph has a $2$-factor with at most
$6|V(G)|/35$ odd cycles. The Petersen graph is not planar: its
$10$ vertices, $15$ edges and girth $5$ violate the planar girth
bound $|E|\le5(|V|-2)/3$. Hence this theorem applies to $G$.
Use the coloring construction in the proof of
Proposition~\ref{prop:edges} with this $2$-factor and its complementary
perfect matching. It yields
\[
 |E_4|\le\frac{6|V(G)|}{35}=\frac{4|E(G)|}{35}.
\]
\end{proof}

The vertex and edge statements concern different colorings. In
particular, no conversion of the five-vertex-coloring bound into a
four-edge-coloring bound is used here.

\appendix
\section{A five-wheel extension}\label{app:wheel}

The proof of the next lemma uses ordinary-color Kempe exchanges,
permutations of the ordinary colors, and planar separation. It does
not use the Four Color Theorem or a computer enumeration.

\begin{lemma}\label{lem:fivewheel}
Let $G$ be a simple plane graph. Suppose that
$H=G[\{z,v_0,v_1,v_2,v_3,v_4\}]$ is a wheel whose center is $z$
and whose rim is $v_0v_1v_2v_3v_4v_0$, and that $d_G(x)=5$
for every $x\in V(H)$. Every proper five-coloring of $G-V(H)$
extends, after changes of ordinary colors, to a proper five-coloring
of $G$ in which every vertex of $H$ has an ordinary color and the
existing fifth color class is unchanged.
\end{lemma}

We first prove the boundary statement needed below. In this
statement only, the ordinary colors are denoted by $0,1,2,3$.
Choose the five-sided face of the embedded wheel as its outer
face. A \emph{port} at a rim vertex is an incidence of an edge
joining that vertex to the colored exterior. Two ports may have the
same exterior endpoint. Their order is the order of the edge
incidences in the embedding, and their colors are the colors of
their exterior endpoints.

\begin{claim}\label{cl:wheelports}
Suppose that all five triangular faces of a plane five-wheel are empty,
that each rim vertex has exactly two ports, and that the exterior
has a proper coloring with colors $0,1,2,3$. This coloring extends
to the wheel, either directly or after one exterior Kempe exchange.
\end{claim}

\begin{proof}
Subscripts on rim vertices are taken modulo five. Let $L_i$ be the
complement in $\{0,1,2,3\}$ of the colors of the two ports at $v_i$.
Then $|L_i|\in\{2,3\}$. The wheel extends precisely when its rim
has a proper coloring from these lists using at most three colors:
the unused color is then available at $z$.

Two connected exterior subgraphs using complementary pairs of colors
are disjoint. Their ports cannot alternate around the rim. Indeed,
after cutting off a narrow neighborhood of the rim and viewing the
exterior as a disk, a path in the first connected subgraph between
two of its ports separates two alternating ports of the other
subgraph. The latter subgraph cannot join those ports without
meeting the path. A small perturbation makes the path meet the
boundary only at its ends, so this argument also applies when a
component has other ports. It concerns incidences and does not
require distinct exterior endpoints. We use this separation
observation throughout.

Assume that the wheel does not extend directly or after any single
exterior Kempe exchange. We first reduce its lists to ten possibilities.
For a string such as $023$, the corresponding list is $\{0,2,3\}$.
A five-digit string denotes rim colors in the order $v_0,\ldots,v_4$.

A proper coloring of the five-cycle with at most three colors has
color-class sizes $2,2,1$. If the singleton occurs at $v_j$, the
two other classes are $\{v_{j+1},v_{j+3}\}$ and
$\{v_{j+2},v_{j+4}\}$. Consequently, direct extension is equivalent
to a system of distinct representatives for
\[
 L_j,\qquad L_{j+1}\cap L_{j+3},\qquad
 L_{j+2}\cap L_{j+4}
\]
for at least one $j$. Since $|L_j|\ge2$, Hall's theorem shows that
failure at $j$ means that one intersection is empty, that both
intersections are the same singleton, or that the union of the
three displayed sets has size at most two. This is also a direct
test for any list calculation below.

Up to a color permutation and a rotation or reflection of the rim,
every list assignment without a direct extension occurs in the
following table:
\begin{center}
\begin{tabular}{cl@{\qquad}cl}
\toprule
Type&Lists $L_0,\ldots,L_4$&Type&Lists $L_0,\ldots,L_4$\\
\midrule
0&$01,01,01,01,01$&5&$01,01,02,23,23$\\
1&$01,01,01,23,23$&6&$01,01,02,23,023$\\
2&$01,01,02,02,03$&7&$01,01,02,023,03$\\
3&$01,01,02,23,02$&8&$01,01,012,23,23$\\
4&$01,01,02,23,03$&9&$01,01,023,23,023$\\
\bottomrule
\end{tabular}
\end{center}
Here and below, inclusion in a table of remaining possibilities
is all that the proof requires. Each excluded possibility has an
explicit coloring certificate.

First suppose that all lists have size two. Regard the distinct
lists as edges of a graph $F$ on the four colors. There are at most
five such edges. If $F$ has one edge, type~0 results. If its edges
are two intersecting edges or the edges of a triangle, all lists
lie in a common three-color set and they are not all equal.
To color a cycle from nonconstant two-element lists, choose two
adjacent vertices with different lists, color one with a color
absent from the other's list, and proceed greedily along the path
ending at the other vertex. The final edge is proper by the initial
choice. Hence these supports extend.

If $F$ consists of two disjoint edges, denote the two lists by $A,B$.
A rim coloring uses at most three colors precisely when at least
one label class is independent: that class can use one color and
the other class can use its two colors along its path components.
Conversely, adjacent vertices with the same list force both colors
of that list. Both label classes contain an adjacent pair only
when the circular word is $AAABB$, up to symmetry. This is type~1.

If $F$ is a three-edge star, its lists may be denoted by $01,02,03$.
Their multiplicities are $3,1,1$ or $2,2,1$. A three-color rim
coloring must omit one of the three nonzero colors. In the first
case omit a singleton color and place its vertex at $v_4$.
The three vertices with the repeated list lie on
$v_0v_1v_2v_3$. Every edge joining two of them can be covered by
one of $v_1,v_2$: if there are two such edges they are consecutive,
and if there is one, at least one end is internal to the path.
Color that covering vertex and $v_4$ with $0$, and color the other
vertices with the nonzero color of their lists. This is proper.
In the $2,2,1$ case again place the singleton at $v_4$ and omit
its nonzero color. Up to reversal and interchange of the repeated
labels, the remaining path words are $aabb$, $abab$, and $abba$.
The last two are colored by selecting, respectively, no further
zero vertex or one internal zero vertex. For $aabb$, its two
equal-label edges require $v_1=v_2=0$, since $v_0,v_3$ are adjacent
to the already zero-colored $v_4$. Omitting either repeated
nonzero color instead makes its adjacent pair both zero.
Thus only $aabbc$, type~2, remains.

The remaining supports are $P_4$, $C_4$, a triangle with a pendant
edge, and $K_4-e$. The following tables contain one representative
of every circular word orbit for these supports. A coloring entry
is a proper rim coloring from the lists using at most three colors;
an entry $T_i$ is the candidate type $i$ above.
\begin{center}
\small
\begin{minipage}[t]{.46\linewidth}
\centering
$P_4$: $A=01,\ B=02,\ C=23$\\[3pt]
\begin{tabular}{cc}
\toprule Word&Rim coloring\\\midrule
$AAABC$&$10102$\\
$AABAC$&$01012$\\
$AABBC$&$01202$\\
$AABCB$&$T_3$\\
$AABCC$&$T_5$\\
$AACBC$&$01202$\\
$ABABC$&$02023$\\
$ABBAC$&$02012$\\
$ABBBC$&$02023$\\
$ABBCB$&$02032$\\
$ABCAC$&$02302$\\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.51\linewidth}
\centering
Triangle with a pendant edge:\\
$A=01,\ B=02,\ C=23,\ D=03$\\[3pt]
\begin{tabular}{cc}
\toprule Word&Rim coloring\\\midrule
$AABCD$&$T_4$\\
$AABDC$&$01202$\\
$ABACD$&$02023$\\
$ABBCD$&$02023$\\
$ABBDC$&$02032$\\
$ABCBD$&$02303$\\
$ABCCD$&$02323$\\
$ABCDB$&$02302$\\
$ABCDC$&$02302$\\
$ABDAC$&$02012$\\
$ABDBC$&$02023$\\
$ABDCC$&$02023$\\
$ABDDC$&$02032$\\
$ACBDC$&$02032$\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
\begin{center}
\small
\begin{minipage}[t]{.46\linewidth}
\centering
$C_4$: $A=01,\ B=12,\ C=23,\ D=03$\\[3pt]
\begin{tabular}{cc}
\toprule Word&Rim coloring\\\midrule
$AABCD$&$10120$\\
$AABDC$&$01202$\\
$ABACD$&$02023$\\
$ABDAC$&$01012$\\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.51\linewidth}
\centering
$K_4-e$: $A=01,\ B=02,\ C=03,$\\
$D=12,\ E=13$\\[3pt]
\begin{tabular}{cc}
\toprule Word&Rim coloring\\\midrule
$ABCDE$&$02021$\\
$ABCED$&$02012$\\
$ABDCE$&$02101$\\
$ABDEC$&$10130$\\
$ABECD$&$02101$\\
$ABEDC$&$02323$\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
We verify completeness of these tables by an orbit count.
The group consists of the ten dihedral symmetries of the rim and
the automorphisms of the indicated support. A word is required
to use every support label. For the identity rim permutation,
only the identity support automorphism fixes such a word.
The numbers of surjections onto three, four, and five labels are,
respectively,
\[
 3^5-3\cdot2^5+3=150,\qquad
 4^5-4\cdot3^5+6\cdot2^5-4=240,\qquad 5!=120.
\]
A nonidentity rotation contributes zero. Its fifth power is the
identity; hence a fixed surjective word would force the support
action to have order dividing five. None of the four support
groups has a nonidentity element of that order, and a word fixed
by a nonidentity rotation alone is constant.

A rim reflection has one fixed position and two exchanged pairs.
With three labels, the identity support action fixes $3!=6$
surjections. For a transposition, the fixed position has the fixed
label. The two exchanged labels occupy just the first position
pair, just the second, or both; these cases have $2,2,4$ choices.
Thus its contribution is eight. With four labels, a surjection
requires a support action with one exchanged pair and two fixed
labels: the fixed position has either fixed label, one position
pair has the other, and the remaining pair has the exchanged
labels in either order. The contribution is $2\cdot2\cdot2=8$.
With five labels, the support action must have two exchanged pairs
and one fixed label. The two position pairs receive the label
pairs in either order and each pair in either orientation, again
giving eight.

The support automorphism groups for $P_4$, $C_4$, the triangle
with a pendant edge, and $K_4-e$ have orders $2,8,2,4$, respectively. The nonidentity $P_4$ action exchanges $A,C$.
For $C_4$, exactly two actions on its edges have cycle type
$2+1+1$. For the triangle with a pendant edge, the sole
nonidentity action exchanges $B,D$. For $K_4-e$, all three
nonidentity actions have cycle type $2+2+1$. Burnside's averaging
formula therefore gives
\[
 \frac{150+5(6+8)}{20}=11,\qquad
 \frac{240+5(2\cdot8)}{80}=4,\qquad
 \frac{240+5\cdot8}{20}=14,\qquad
 \frac{120+5(3\cdot8)}{40}=6.
\]
The words in each table are its distinct lexicographically least
representatives under these actions, where $A<B<C<D<E$.
Their numbers are exactly the orbit counts just derived.
Thus the tables are complete. This proves that two-element lists
leave only types~0--5.

For lists of size three, choose two-element sublists first.
Removing colors cannot create an extension, so the resulting
assignment may be normalized to a type $0,\ldots,5$.
An addition $(i,c)$ means adjoining color $c$ to its list at $v_i$.
The following table records all single additions and all pairs
not excluded by the certificates below. Subscripts record the
normalized resulting type.
\begin{center}
\small
\begin{tabular}{c@{\quad}l@{\quad}l}
\toprule
Starting type&Remaining single additions&Remaining pairs\\
\midrule
0&none&none\\
1&$(0,2)_8,(0,3)_8,(2,2)_8,(2,3)_8$
 &$\{(0,2),(2,2)\}_9,\ \{(0,3),(2,3)\}_9$\\
2&$(0,3)_7,(3,3)_7$&none\\
3&$(2,3)_6,(4,3)_6$&$\{(2,3),(4,3)\}_9$\\
4&$(2,3)_6,(3,0)_7,(4,2)_6$&$\{(2,3),(4,2)\}_9$\\
5&$(0,2)_6,(2,1)_8,(2,3)_8,(4,0)_6$
 &$\{(0,2),(2,1)\}_9,\ \{(2,3),(4,0)\}_9$\\
\bottomrule
\end{tabular}
\end{center}
For type~0, an addition $(i,c)$ is handled by coloring $v_i$ with
$c$ and the remaining four vertices alternately $0,1$.
Every other excluded single addition is covered by the next
table; the expression $(i,c):w$ gives the added color and a valid
rim coloring.
\begin{center}
\small
\begin{tabular}{c@{\quad}l}
\toprule Type&Excluded additions and coloring certificates\\\midrule
1&$(1,2):02023,\ (1,3):03023,\ (3,0):10102$\\
 &$ (3,1):01012,\ (4,0):10120,\ (4,1):01021$\\[2pt]
2&$(0,2):20203,\ (1,2):02023,\ (1,3):03023,\ (2,1):10103$\\
 &$ (2,3):01303,\ (3,1):01013,\ (4,1):01021,\ (4,2):01202$\\[2pt]
3&$(0,2):20230,\ (0,3):30230,\ (1,2):02032,\ (1,3):03032$\\
 &$ (2,1):10120,\ (3,0):01202,\ (3,1):01012,\ (4,1):01021$\\[2pt]
4&$(0,2):20230,\ (0,3):30230,\ (1,2):02023,\ (1,3):03023$\\
 &$ (2,1):10120,\ (3,1):01013,\ (4,1):01021$\\[2pt]
5&$(0,3):30232,\ (1,2):02023,\ (1,3):03023$\\
 &$ (3,0):01202,\ (3,1):01012,\ (4,1):01021$\\
\bottomrule
\end{tabular}
\end{center}
Pairs of remaining single additions at the same vertex are disallowed,
because every list has size at most three. The pairs at distinct
vertices absent from the first table have these certificates:
\begin{center}
\small
\begin{tabular}{clc@{\qquad}clc}
\toprule
Type&Pair&Rim&Type&Pair&Rim\\\midrule
1&$(0,2),(2,3)$&$20323$&4&$(3,0),(4,2)$&$01202$\\
1&$(0,3),(2,2)$&$30232$&5&$(0,2),(2,3)$&$20323$\\
2&$(0,3),(3,3)$&$30230$&5&$(0,2),(4,0)$&$20230$\\
4&$(2,3),(3,0)$&$01303$&5&$(2,1),(4,0)$&$10120$\\
\bottomrule
\end{tabular}
\end{center}
Every triple either contains a pair excluded here or adds two
colors at one vertex. Further additions cannot invalidate a
coloring certificate. The normalized types in the first table
are obtained by color permutations and rim symmetries directly
from the ten displayed list patterns. This proves the required
classification also when some lists have size three.

We now eliminate the ten types by Kempe exchanges. The notation
$i:c$ denotes a port at $v_i$ with color $c$; if both ports have
the same color, their incidences are distinguished when needed.
In the next tables, $ab$ denotes the palette $\{a,b\}$, and
$s;w$ prescribes color $s$ at the center and the five-digit word
$w$ on the rim. An \emph{in} port belongs to the exchanged component,
whereas an \emph{out} port does not. Each certificate works for every
choice of the other ports in that component.

For seven types the required forced connections are as follows.
All ports in $A$ must belong to one component of the first
palette, and all ports in $B$ to one component of the second.
\begin{center}
\small
\begin{tabular}{ccll}
\toprule Type&Palettes&$A$&$B$\\\midrule
0&$02/13$&$\{0:2,1:2,2:2,3:2,4:2\}$
 &$\{0:3,1:3,2:3,3:3,4:3\}$\\
1&$02/13$&$\{1:2,3:0,4:0\}$&$\{1:3,3:1,4:1\}$\\
3,6,9&$02/13$&$\{0:2,1:2,3:0\}$&$\{0:3,1:3,3:1\}$\\
5&$03/12$&$\{0:3,1:3,3:0\}$&$\{1:2,3:1,4:1\}$\\
8&$13/02$&$\{0:3,1:3,3:1,4:1\}$&$\{1:2,3:0,4:0\}$\\
\bottomrule
\end{tabular}
\end{center}
Except for type~0, each connection follows from the certificates
below. If an indicated in port and out port belonged to different
components, exchanging the component through the in port would
extend the wheel. Thus the two ports belong to the same component,
and the displayed pairs connect all ports of the required set.
\begin{center}
\small
\begin{tabular}{ccccc}
\toprule Type&Palette&In&Out&Center; rim\\\midrule
1&$02$&$1:2$&$3:0$&$0;12123$\\
1&$02$&$1:2$&$4:0$&$0;12132$\\
1&$13$&$1:3$&$3:1$&$1;03032$\\
1&$13$&$1:3$&$4:1$&$1;03023$\\
3,6,9&$02$&$0:2$&$1:2$&$1;20230$\\
3,6,9&$02$&$0:2$&$3:0$&$3;21020$\\
3,6,9&$13$&$0:3$&$3:1$&$1;30230$\\
3,6,9&$13$&$1:3$&$3:1$&$1;03032$\\
5&$03$&$0:3$&$3:0$&$0;31232$\\
5&$03$&$1:3$&$3:0$&$0;13232$\\
5&$12$&$1:2$&$3:1$&$1;02023$\\
5&$12$&$1:2$&$4:1$&$1;02032$\\
8&$13$&$0:3$&$3:1$&$1;30232$\\
8&$13$&$1:3$&$3:1$&$1;03032$\\
8&$13$&$1:3$&$4:1$&$1;03023$\\
8&$02$&$1:2$&$3:0$&$0;12123$\\
8&$02$&$1:2$&$4:0$&$0;12132$\\
\bottomrule
\end{tabular}
\end{center}
Each row is checked by comparing its five rim colors with the
port colors after the indicated transposition. Rim colors outside
the exchanged palette are unaffected; those in the palette are
available by the stated in and out conditions.
For example, in the first row, the swap removes color~2 at the
rim-$1$ port and preserves color~0 at the rim-$3$ port.
The colors $1,3$ at the other rim vertices are outside the
palette, so $12123$ is valid independently of all other memberships.

For type~0, a $02$-component meeting a nonempty proper subset of
the five color-$2$ ports changes their lists from $01$ to $12$.
The resulting nonconstant two-element lists lie in $\{0,1,2\}$,
so the earlier cycle argument extends with center color~3.
All five ports therefore lie in one $02$-component. The symmetric
argument places all color-$3$ ports in one $13$-component.

In every forced-connection row except type~5, the two components
meet at least three common rim positions. Restricting attention
to one port of each component at three such positions gives
three consecutive mixed pairs around the boundary. There are
at least three changes between the two component labels, hence
at least four, since the number of changes in a circular word is
even. Four alternating ports follow. For type~5 they occur
already at the distinct positions $A$ at $0$, $B$ at $1$,
$A$ at $3$, and $B$ at $4$. Both conclusions contradict planar
separation.

It remains to treat types~2, 4, and 7.
\emph{Type~2 has lists $01,01,02,02,03$.}
For the complementary palettes $01$ and $23$, the following
certificates force a $01$-component containing
$A=\{2:1,3:1,4:1\}$ and a $23$-component containing
$B=\{2:3,4:2\}$:
\begin{center}
\begin{tabular}{cccc}
\toprule Palette&In&Out&Center; rim\\\midrule
$01$&$2:1$&$3:1$&$2;10103$\\
$01$&$2:1$&$4:1$&$3;10120$\\
$23$&$2:3$&$4:2$&$2;01303$\\
\bottomrule
\end{tabular}
\end{center}
Fix the direction in which the rim positions occur as
$0,1,2,3,4$. The $A$-port at position~3 lies between its
ports at positions~2 and~4. To avoid alternation, the $B$-port
at~2 must precede the $A$-port there, and the $B$-port at~4
must follow the $A$-port there. Thus the respective local
port orders at~2 and~4 are $31$ and $12$.

Now consider palettes $03$ and $12$, and denote the four
$03$-ports by $a=0:3$, $b=1:3$, $c=2:3$, $d=3:3$.
A nonempty intersection of a $03$-component with these four
ports must belong to
\[
 \{a,\ ab,\ abc,\ d,\ cd,\ bcd,\ abcd\}.
\]
Here, for example, $ab$ means the subset $\{a,b\}$.
All other nonempty subsets admit the following extensions after
their $03$ exchange:
\begin{center}
\begin{tabular}{cc@{\qquad}cc}
\toprule Subset&Center; rim&Subset&Center; rim\\\midrule
$b$&$1;03023$&$ad$&$1;30230$\\
$c$&$2;01303$&$bd$&$1;03023$\\
$ac$&$2;10303$&$abd$&$2;13030$\\
$bc$&$2;01303$&$acd$&$1;30230$\\
\bottomrule
\end{tabular}
\end{center}
The complementary $12$-palette has a component containing
$M=\{0:2,1:2,2:1,3:1\}$. To see this, the in/out pairs
$0:2\,/\,2:1$ and $1:2\,/\,3:1$ have certificates
$1;20203$ and $1;02023$. For the in/out pair
$0:2\,/\,1:2$, the certificate is $3;21020$ if $3:1$ is
outside the exchanged component and $2;01013$ if it is inside.
These three forced connections join all four ports of $M$.

A $03$-component containing at least three of $a,b,c,d$ would
alternate with $M$, since the two components would meet at least
three common rim positions. Of the remaining possible blocks
$a,ab,d,cd$, covering $b$ forces $ab$ and covering $c$ forces
$cd$. Thus $ab$ and $cd$ are the two blocks.
For the block $cd$, the $M$-ports at positions~0 and~1 are
outside the interval from position~2 to position~3.
To avoid alternation, the $M$-port at~2 must precede $c$.
The local order at~2 is therefore $13$, contrary to $31$ above.

\emph{Type~4 has lists $01,01,02,23,03$.}
For palettes $02$ and $13$, a $13$-component contains
$M=\{0:3,1:3,3:1,4:1\}$. The required forced connections
have these certificates:
\begin{center}
\begin{tabular}{cccl}
\toprule In&Out&Additional condition&Center; rim\\\midrule
$0:3$&$3:1$&none&$1;30230$\\
$1:3$&$4:1$&none&$1;03023$\\
$0:3$&$1:3$&$3:1$ outside&$1;30230$\\
$0:3$&$1:3$&$3:1$ inside&$2;31010$\\
\bottomrule
\end{tabular}
\end{center}
Denote the $02$-ports by $a=0:2$, $b=1:2$, $c=3:0$,
$d=4:2$. Their nonempty component blocks must lie in
\[
 \{c,\ bc,\ abc,\ d,\ ad,\ abd,\ abcd\}.
\]
The certificates excluding the other eight subsets appear below.
Blocks of size at least three alternate with $M$. Among the
remaining blocks $c,bc,d,ad$, covering $a$ forces $ad$, and
covering $b$ forces $bc$. For $ad$, the $M$-ports at positions
1 and~3 force the local orders $23$ at~0 and $12$ at~4.
For $bc$, the $M$-ports at~0 and~4 force $32$ at~1 and
$01$ at~3.

Next use palettes $03$ and $12$. A $12$-component contains
$M'=\{0:2,1:2,2:1,3:1\}$. The in/out pairs
$0:2\,/\,2:1$ and $1:2\,/\,3:1$ have certificates
$1;20230$ and $1;02023$. For the pair
$0:2\,/\,1:2$, the two possibilities that $3:1$ is outside
or inside have certificates $3;21020$ and $2;01013$.
Now denote the $03$-ports by
$a'=0:3$, $b'=1:3$, $c'=2:3$, $d'=3:0$.
The remaining component blocks have the same pattern,
\[
 \{c',\ b'c',\ a'b'c',\ d',\ a'd',\ a'b'd',\ a'b'c'd'\}.
\]
For completeness, the excluded subsets for both palette choices
have these explicit certificates; the second column of certificates
uses primed port names:
\begin{center}
\begin{tabular}{ccc}
\toprule Subset&$02$ exchange&$03$ exchange\\\midrule
$a$&$1;20230$&$1;30230$\\
$b$&$1;02023$&$1;03023$\\
$ab$&$3;12020$&$2;13030$\\
$ac$&$1;20203$&$1;30230$\\
$bd$&$1;02023$&$1;03023$\\
$cd$&$3;01202$&$2;01303$\\
$acd$&$3;10202$&$2;10303$\\
$bcd$&$3;01202$&$2;01303$\\
\bottomrule
\end{tabular}
\end{center}
Again blocks of size at least three alternate with $M'$, so the
partition must be $a'd'\,|\,b'c'$. The $M'$-ports at~1 and~2,
compared with $a'd'$, force orders $32$ at~0 and $10$ at~3.
The $M'$-ports at~0 and~3, compared with $b'c'$, force $23$
at~1 and $31$ at~2. In particular, position~0 has order $32$,
contrary to the order $23$ forced by the first palette choice.

\emph{Type~7 has lists $01,01,02,023,03$.}
Its three color-$3$ ports occur at positions~0, 1, and~2.
They lie in one $03$-component $M$, since every nonempty
proper subset has an extension certificate:
\begin{center}
\begin{tabular}{cc@{\qquad}cc}
\toprule Positions&Center; rim&Positions&Center; rim\\\midrule
$\{0\}$&$1;30230$&$\{0,1\}$&$2;13030$\\
$\{1\}$&$1;03023$&$\{0,2\}$&$2;10303$\\
$\{2\}$&$2;01303$&$\{1,2\}$&$2;01303$\\
\bottomrule
\end{tabular}
\end{center}
Let $N$ be the $12$-component through the color-$2$ port at
position~1. If $N$ avoids both color-$1$ ports at position~3,
exchanging $N$ admits $1;02023$, independently of all other
memberships. Indeed, color~0 remains available at positions~0
and~2, color~2 becomes available at~1 and remains available at~3,
and color~3 remains available at~4.
Hence $N$ meets a port at position~3.
The color-$2$ port at~1 lies in one of the two boundary intervals
between the $M$-ports at~0, 1, and~2 whose interiors omit
position~3. Connecting it to position~3 therefore alternates
with two ports of $M$. This contradicts planar separation and
completes the proof of the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:fivewheel}]
Return to the ordinary palette $\{1,2,3,4\}$ and the fifth color~5.
If an exterior fifth-colored vertex has a neighbor in $H$, delete
the existing fifth color class temporarily. That neighbor now has
degree at most four. Delete it, and then delete the remaining
vertices of $H$ in an order in which each has an already deleted
neighbor; such an order exists because $H$ is connected.
Each deleted vertex has current degree at most four, since its
original degree was five. Lemma~\ref{lem:lowdegree}, applied in
reverse order, colors $H$ with ordinary colors. The original fifth
color class can then be restored unchanged.

We may assume that every exterior neighbor of $H$ has an ordinary
color. Choose the unbounded face so that the center and its spokes
are inside the rim. Every component of $G-V(H)$ lies in a single
face of the embedded wheel: a connected subgraph disjoint from
$H$ cannot pass between its faces. Since $z$ already has its
five neighbors in $H$, a component in the triangular face
$zv_iv_{i+1}$ can attach only to $v_i,v_{i+1}$.

Temporarily remove all components in these triangular faces.
Every rim vertex has at most two ports to the remaining exterior,
because three of its five incident edges belong to $H$.
When it has fewer than two, add fresh leaves adjacent only to that
rim vertex, embedded on the exterior side, and color them with
arbitrary ordinary colors. There are now exactly two ports at
every rim vertex. In the graph induced by the colored exterior
these leaves are isolated. Thus a Kempe exchange involving one
of them either changes no original vertex or is an ordinary
Kempe exchange on the original exterior.

Delete the exterior fifth-colored vertices temporarily. None is
adjacent to the wheel, so the port colors are unaffected.
Relabel the four ordinary colors as $0,1,2,3$ and apply
Claim~\ref{cl:wheelports}. Restore the labels, the original fifth
color class, and discard the dummy leaves. The outer components
and the wheel are now properly colored, and the wheel uses only
ordinary colors.

Finally consider an omitted component $C$ in a triangular sector.
Its attachment vertices are two adjacent rim vertices $u,v$,
or a subset of these. Their present colors $a,b$ are distinct.
Each has at most two neighbors in $C$, so at most two old
ordinary colors are forbidden as preimages of $a$, and at most
two as preimages of $b$. Form a bipartite graph with four
target-color vertices and four old-color vertices; a pair is
allowed when that old color can be sent to that target color
without a conflict on an attachment edge.
Only the target rows $a,b$ can have forbidden entries, and each
has at most two. A single row has at least two neighbors.
Two rows have at least two neighbors in their union.
Any three or four rows include an unrestricted row, so their
neighbor union contains all four old colors. Hall's theorem
therefore supplies a permutation of the ordinary colors that
avoids every attachment conflict. Apply it within $C$ and keep
color~5 fixed. Repeating this independently for all omitted
components completes the coloring.

This last step also covers separating triangular faces and
multiple components in a face. Repeated exterior endpoints
throughout the proof impose additional equalities between
component memberships; all arguments used incidences and remain
valid under those equalities. No new fifth-colored vertex has
been introduced.
\end{proof}

\end{document}